\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=25mm]{geometry}
\usepackage{booktabs,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\allowdisplaybreaks[1]
\newcommand{\PaperTitle}{Catalyst cancellation and GHZ divisibility for projective configurations}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\bfseries\fontsize{16}{20}\selectfont Catalyst cancellation and GHZ divisibility\\for projective configurations}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace 29 December 2026}
\newcommand{\C}{\mathbb C}
\newcommand{\End}{\operatorname{End}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\spann}{\operatorname{span}}
\newcommand{\cU}{\mathcal U}
\newcommand{\cA}{\mathcal A}
\newcommand{\pe}{\simeq_{\mathrm{proj}}}
\newcommand{\leqv}{\simeq_{\mathrm{loc}}}
\newcommand{\degto}{\rightsquigarrow}

\begin{document}
\maketitle

\begin{abstract}
Over the complex numbers, an auxiliary tensor can change whether one
projective configuration degenerates to another. For every integer
$m\ge2$ we construct a fixed pair of simple spanning configurations
whose labelled tensors admit such a degeneration with a GHZ catalyst
of local dimension $q\ge1$ exactly when $m$ divides $q$.
We allow arbitrary mixing within each grouped leg.
For invertible local maps every nonzero catalyst cancels
over any field, even for repeated points. We recover the point
multiplicities from central projections and linear incidence tests.
Over the complex numbers, every proper degeneration between simple
records of equal column rank increases the number of column components.
We give an exact formula for the drop in differential rank that also
accounts for multiplicities. For simple configurations with spanning
target, a concise catalyst with only trivial central projections
preserves the existence of a degeneration.
\end{abstract}

\setlength{\abovedisplayskip}{8pt plus 2pt minus 4pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 4pt}

\section{What a catalyst can change}\label{sec:question}

Can a diagonal auxiliary tensor of local dimension two enable a
transformation that fails in dimension three?
For the thirty-point configurations of Example~\ref{ex:thirty},
every even diagonal size works and every odd size fails.
To see why, we first specify how a tensor records the points.

Let $X=(x_i)_{i\in I}$ be a list of nonzero vectors in a
finite-dimensional space $V$ over a field $K$, with $I$ finite. Write
\[
             L_X=\sum_{i\in I}e_i\otimes e_i\otimes x_i .
\]
On the input slots $e_i$ acts by coordinate evaluation. Thus
each point is recorded on two label legs. We write $X\pe Y$ if
there are a permutation $\sigma$ of $I$, an $e\in\GL(V)$ and scalars
$c_i\ne0$ with $e x_i=c_i y_{\sigma(i)}$. A list is \emph{simple}
if its directions are pairwise distinct. We keep the same $I,V$
for both endpoints.

Adjoin a fixed nonzero tensor $R\in A^*\otimes B^*\otimes C$, called
a catalyst, and group corresponding legs. Unless otherwise specified
all spaces are finite dimensional. We identify tensors with bilinear
maps by evaluation on the first two slots. Each grouped input is a
list, since $(e_i\otimes\ell)(a)=\ell(a_i)$ for $\ell\in A^*$,
and likewise for $B$. Thus the grouped product is
\begin{equation}\label{eq:mixed}
 T_X(R)(a,b)=\sum_{i\in I}x_i\otimes R(a_i,b_i),
 \qquad a\in A^I,\quad b\in B^I .
\end{equation}
We often abbreviate it to $T_X$. We write $T\leqv S$ if
$fT(a,b)=S(pa,qb)$ for invertible linear maps $p,q,f$ and all $a,b$.
Every map on an input leg is the transpose of a map on its dual,
so all coordinates of a given leg may mix. For example, when $R=L_X$,
interchanging the two copies on all three legs preserves the product
but interchanges the label and auxiliary indices.

For $K=\C$ write $T\degto S$ if $S$ is a limit in the usual complex
topology of maps $(a,b)\mapsto fT(pa,qb)$. The three maps can vary
and may be singular. We call this a \emph{one-term degeneration}.
Each approximant is a single local image. A degeneration is
\emph{proper} if $T$ and $S$ are locally inequivalent. In $T_X(R)\degto T_Y(R)$
we prescribe the same catalyst in the limit. We impose no separate
return condition on the approximants.

\begin{theorem}[Cancellation]\label{thm:main}
Fix any $R\ne0$. Over every field,
\[
                T_X\leqv T_Y\quad\Longleftrightarrow\quad X\pe Y \quad\Longleftrightarrow\quad L_X\leqv L_Y .
\]
The lists may repeat points and need not span.

Over $\C$, write $r_X$ for the dimension of the column span and
$b_X$ for the number of connected components of the column matroid,
as defined in Section~\ref{sec:deg}.
A degeneration $T_X\degto T_Y$ implies $r_Y\le r_X$.
Suppose $r_Y=r_X$ and $Y$ is simple. Then such a degeneration forces
$X$ to be simple and either $X\pe Y$ or $b_X<b_Y$.
In particular, under these hypotheses, if $b_Y\le b_X$ or $b_Y\le1$, then
\[
                 T_X\degto T_Y\quad\Longleftrightarrow\quad X\pe Y .
\]
\end{theorem}

To see what follows from $X\pe Y$, suppose $e x_i=c_i y_{\sigma(i)}$. Use
\[
 (pa)_{\sigma(i)}=c_i a_i,\qquad (qb)_{\sigma(i)}=b_i,\qquad
 f=e\otimes 1_C .
\]
Then $fT_X(a,b)=T_Y(pa,qb)$ by~\eqref{eq:mixed}. In the complex case
the constant sequence with inputs $p^{-1},q^{-1}$ and output $f$
gives a degeneration. For $L_X\leqv L_Y$ use the same label permutation
and scales with output $e$.

When the number of components increases, the catalyst itself can
determine whether a degeneration exists. Let
$G_q(a,b)=(a_h b_h)_{h=1}^q$ on two copies of $\C^q$. Its tensor is
$\mathrm{GHZ}_q=\sum_{h=1}^q e_h\otimes e_h\otimes e_h$, with the last
$e_h$ the $h$th coordinate vector.

\begin{theorem}[Divisibility]\label{thm:divisor}
For each integer $m\ge2$ there are two simple spanning configurations
$X,Y$ of $8m^2-2$ points in $\C^{8m^2-4m}$ with
$b_X=2m-1$ and $b_Y=4m-2$ such that $L_X\not\rightsquigarrow L_Y$ and, for
every integer $q\ge1$,
\[
         T_X(G_q)\degto T_Y(G_q)\quad\Longleftrightarrow\quad m\mid q .
\]
The same test holds if each scalar product $a_h b_h$ is replaced by
a bilinear dot product of any common positive width.
\end{theorem}

The same pair therefore works at $q=m$, fails at $q=m+1$, and works at
$q=2m$. The obstruction comes from the lengths of minimal column
dependencies. Each diagonal coordinate supplies a copy of every
source block. A degeneration must divide these blocks into pairs
of circuits of the prescribed target lengths. For one distinguished block,
exactly $q/m$ copies must use the split into unequal lengths.
We make no claim about minimum dimensions among unrestricted catalysts.

In Theorem~\ref{thm:main} the column ranks automatically agree in
any degeneration to a spanning target. With repeated points, the rank formula
also counts ordered pairs of labels in the same direction. Corollary~\ref{cor:strata} makes this precise.

Figure~\ref{fig:route} outlines the proof of cancellation.
Sections~\ref{sec:rec} and~\ref{sec:iso} treat invertible transformations
over any field. Section~\ref{sec:deg} computes the change of differential
rank and treats complex limits, including repeated points.
Section~\ref{sec:prod} recovers all factors of products on projective lines.
Sections~\ref{sec:det} and~\ref{sec:divisor} prove Theorem~\ref{thm:divisor}
by reducing arbitrary local images to a single matching of the columns.
Finally Section~\ref{sec:central} treats concise catalysts with no
nontrivial central projections. For these, adjoining the catalyst
preserves the existence of a degeneration between simple configurations
with spanning target, even when their component counts differ.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,font=\small,align=center]
\node (d) at (0,1.65) {$T_X\degto T_Y$};
\node (t) at (7.5,1.65) {$T_X\leqv T_Y$};
\node (b) at (7.5,0) {equivalent subspace lists};
\node (x) at (0,0) {$X\pe Y$};
\draw[->] (d) -- node[above] {equal differential ranks} (t);
\draw[->] (t) -- node[right] {weighted supports} (b);
\draw[->] (b) -- node[above] {incidence counts} (x);
\end{tikzpicture}
\caption{The upper arrow uses equality of differential ranks over
$\C$. The other arrows work over any field. On the right a single
output isomorphism transports a list of subspaces with multiplicities.
The last step recovers the points without grouping these subspaces
by label.}
\label{fig:route}
\end{figure}

\paragraph{Related work.}
For a two-dimensional leg, Chitambar, Miller and Shi
\cite[Theorem~1]{CMS} classify reversible transformations by matrix
pencils, in coordinates with finite elementary divisors.
The output in~\eqref{eq:mixed} can have arbitrarily large dimension.
Neven et al.\ \cite[Appendix~A, before Observation~11]{Neven}
use the term \emph{reversible SLOCC catalysis} for fully entangled
states of fixed local dimensions that become locally equivalent only
after adjoining an auxiliary state. Theorem~\ref{thm:main} excludes
this phenomenon for our records. Theorem~\ref{thm:divisor} instead
concerns a directed limit.

Chen et al.\ \cite[Theorem~10]{Chen} use direct sums to pass from
a stochastic multi-copy transformation to a catalyst-assisted one.
Li~\cite[Theorem~2.1 and Lemma~2.6]{Li} studies semidirect sums with
a shared leg and proves that a catalyst in a degeneration can be removed
at the level of asymptotic restriction. L\"u~\cite[Proposition~2.1]{Lu}
separates a shared leg by a degeneration using several copies.
We ask about one copy at a time and keep the catalyst fixed.
For powers of two inequivalent four-point sets, the earlier obstruction
in~\cite[Corollary~4.2]{DE} treats exact transformations and acts
separately on the digits and the catalyst in the third leg. In our
comparison over $\C$ the entire grouped output may mix.

For the action of row operations and independent column scalings on
a full-rank $d\times n$ matrix, Berget and Fink
\cite[Section~3, Proposition~3.1]{BF} give orbit closure dimension
$d^2+n-b_X$ and discuss the role of flags in limits. Our local
maps initially act on three tensor legs. The determinant test of
Section~\ref{sec:det} recovers column limits for bare records even
from this larger class of transformations.

An earlier version~\cite{earlier} treated simple complex configurations,
with a spanning hypothesis for invertible cancellation and equal
component counts for degeneration. Here we allow arbitrary fields and
multiplicities for invertible cancellation, determine the rank changes
in degenerations, and distinguish the effects of different catalysts.

\section{Recovery from ungrouped subspaces}\label{sec:rec}

For a nonempty finite list $\cU=(U_j)_{j\in J}$ of nonzero subspaces of $C$
form the list
\begin{equation}\label{eq:blocks}
 \cA(X,\cU)=(x_i\otimes U_j)_{(i,j)\in I\times J}.
\end{equation}
Both points and subspaces may repeat, and the $U_j$ may have
different dimensions.

\begin{theorem}[Subspace cancellation]\label{thm:rec}
Over any field, suppose one invertible map on $V\otimes C$ carries
$\cA(X,\cU)$ to $\cA(Y,\cU)$ up to a permutation of $I\times J$.
Then $X\pe Y$. Here all columns are nonzero and $C$ may have
arbitrary dimension.
\end{theorem}

For a list $P$ of nonzero vectors and an arbitrary list $Z$ in $V$,
both indexed by $I$, let $K(Z,P)$ count the maps $j:I\to J$ passing the following test. For each
specified position $k\in I$ there must exist a linear
$F_k:V\to V\otimes C$ and vectors $u_{ki}$ such that
\begin{equation}\label{eq:probe}
 F_k z_i=p_i\otimes u_{ki},\qquad u_{ki}\in U_{j(i)}\quad(i\in I),
          \qquad u_{kk}\ne0.
\end{equation}
For one $k$, its witness must satisfy \emph{all} the incidences.
Changing the witness with $k$ lets us work even over finite fields.
Each successful $j$ is counted once. Write $c(P)=(K(Z,P))_Z$ for
the resulting profile, ordered coordinatewise.

\begin{lemma}\label{lem:probe}
The following are equivalent for $P,Q$.
\begin{enumerate}
\setlength{\itemsep}{0pt}
\setlength{\parskip}{0pt}
\item $K(P,Q)>0$.
\item For every $k$ there is a linear map $g_k$ on $V$ with
      $g_kp_i=d_{ki}q_i$ for every $i$, where $d_{kk}\ne0$.
\item $c(P)\le c(Q)$.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first implication contract the second factor of a witness
for $k$ with a functional taking $u_{kk}$ to one.
For the second, postcompose any witness for $K(Z,P)$ at $k$ with
$g_k\otimes1$. This works for $K(Z,Q)$ at the same indices $j(i)$
as shown in Figure~\ref{fig:probe}. Finally $K(P,P)>0$ by taking a
single nonzero $u$ in one $U_j$ and using $v\mapsto v\otimes u$
throughout. Thus profile domination gives $K(P,Q)>0$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,font=\small,align=center]
\node (z) at (0,0) {$z_i$};
\node (p) at (3.2,0) {$p_i\otimes u_{ki}$};
\node (q) at (7.9,0) {$q_i\otimes(d_{ki}u_{ki})$};
\draw[->] (z) -- node[above] {$F_k$} (p);
\draw[->] (p) -- node[above] {$g_k\otimes 1$} (q);
\node at (3.2,-.7) {$u_{ki}\in U_{j(i)}$};
\node at (7.9,-.7) {$d_{ki}u_{ki}\in U_{j(i)}$};
\end{tikzpicture}
\caption{Transport of the test at a fixed position $k$. The second
vector stays in the assigned subspace for every $i$. Its nonvanishing
is required only at $i=k$.}
\label{fig:probe}
\end{figure}

\begin{lemma}\label{lem:profile}
We have $c(P)=c(Q)$ precisely when some automorphism of $V$ takes
each $p_i$ to a nonzero multiple of $q_i$ in the given order.
\end{lemma}
\begin{proof}
An automorphism and its inverse give both inequalities in
Lemma~\ref{lem:probe}. Conversely, any independent sublist of $Q$ is
independent in $P$. Indeed applying $g_k$ to a relation among the
corresponding $p_i$ forces its coefficient at $k$ to vanish, for
each $k$ in that sublist. By symmetry the same labels $B$ give a
basis of each span. Write $p_i=\sum_{b\in B}\alpha_{ib}p_b$ and
$q_i=\sum_{b\in B}\beta_{ib}q_b$. Comparing coordinates yields
\[
              \alpha_{ib}d_{kb}=\beta_{ib}d_{ki}\qquad(k\in I).
\]
Let $S_i=\{k:d_{ki}\ne0\}$, a nonempty set. The two coefficients
$\alpha_{ib},\beta_{ib}$ vanish together. If both are nonzero then
$S_b=S_i$. Select one $r(S)\in S$ for each distinct such set and put
$d_i=d_{r(S_i),i}$. Thus $\alpha_{ib}d_b=\beta_{ib}d_i$ in all cases.
The map $p_b\mapsto d_bq_b$ gives the required isomorphism between
the spans. Extend it by an isomorphism of complements.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rec}]
For any $Z$ the totals
\begin{equation}\label{eq:totals}
       \sum_{a:I\to I} K(Z,X\circ a)
         =\sum_{b:I\to I} K(Z,Y\circ b)
\end{equation}
agree. A pair $(a,j)$ is just an ordered tuple of blocks
from~\eqref{eq:blocks}. For each $k$ the test asks for one map sending
each $z_i$ into its assigned block with nonzero image at $k$, since
all point representatives are nonzero. The block isomorphism and
its inverse transport these tests.

Group each sum by distinct profiles, counting self-maps with each
profile. If any multiplicities differ, take a maximal profile $c(P)$
among the finitely many discrepancies. Evaluate~\eqref{eq:totals}
at $Z=P$. Each contributing profile dominates $c(P)$ by
Lemma~\ref{lem:probe}, so all other contributions agree by maximality.
The remaining coefficient $K(P,P)$ is positive, a contradiction.

It remains to discard noninjective self-maps while retaining repeated
points. Fix the desired profile $c(Y)$ and let $f(a)$ indicate
$c(X\circ a)=c(Y)$. Define $g$ in the same way using $Y$ in place of
$X$. Equal profiles stay equal under any common reindexing by
Lemma~\ref{lem:profile}. Thus for every self-map $r$,
\[
                   \sum_a f(a\circ r)=\sum_a g(a\circ r).
\]
Indeed pair the maps on the two sides by their equal profiles
before reindexing.

Whenever nonnegative integer-valued functions $f,g$ satisfy these
identities, their sums remain equal if one forbids collisions
$a(i)=a(j)$ at any set of pairs.
Induct on the number of forbidden pairs. For the last pair $(i,j)$
with $i\ne j$ subtract the contribution where $a(i)=a(j)$ from the
sum subject to the other prohibitions. Let $r$ send $i$ to $j$ and
fix every other index. Each map with the collision is $a\circ r$
in exactly $|I|$ ways. Apply induction to $a\mapsto f(a\circ r)$
and its counterpart for $g$, sending the remaining forbidden pairs
through $r$ on both coordinates. The hypotheses persist by composition,
and we can cancel the positive integer factor $|I|$.
A forbidden pair with equal entries gives two empty sums.

Forbid all collisions at distinct indices. The remaining maps are
permutations. The identity contributes on the $Y$ side, so some
permutation $\tau$ has $c(X\circ\tau)=c(Y)$. Lemma~\ref{lem:profile}
concludes the proof, including the case $I=\varnothing$.
\end{proof}

\section{Finding the subspaces in a bilinear map}\label{sec:iso}

We need an intrinsic way to produce~\eqref{eq:blocks} from $T_X$.
Choosing a nonsingular slice would put a restriction on the catalyst.
Instead we use adjoints of bilinear maps, in the sense of
Wilson~\cite[\S2.1, preceding Remark~2.4]{Wilson}. We give the
argument directly, including the case of degenerate inputs.

An \emph{adjoint pair} for $R$ is a pair of endomorphisms $(P,Q)$
of $A,B$ with $R(Pa,b)=R(a,Qb)$ for all $a,b$. We call $P$ a
\emph{central projection for $R$} if it has such an adjoint and,
for every $a,b$ and every adjoint pair $(F,G)$,
\begin{equation}\label{eq:central}
 R(P^2a,b)=R(Pa,b), \qquad R(PFa,b)=R(Pa,Gb).
\end{equation}
The last expression is
$R(FPa,b)$. Thus both idempotence and commutation are tested after
evaluation by $R$.

Call $U_P=\spann\{R(Pa,b):a\in A,\ b\in B\}$ the \emph{support} of $P$.
For $R\ne0$, consider only the nonzero supports of central projections.
Let $\cU(R)$ be the set of distinct supports of least dimension
among these.

\begin{lemma}\label{lem:central}
The family $\cU(R)$ is nonempty and finite. A local equivalence with
output map $f$ sends the family for one bilinear map onto the family
for the other by $U\mapsto fU$.
\end{lemma}
\begin{proof}
The identity has nonzero support. If $P,F$ are central projections
then $PF$ is one as well. Its adjoint is the reversed product of
adjoints. To verify idempotence take an adjoint $G$ of $F$ and compute
\[
 R(PFPFa,b)=R(P^2Fa,Gb)=R(PFa,Gb)=R(PF^2a,b)=R(PFa,b).
\]
The last equality follows by moving $P$ to its adjoint. Commuting a
third adjointable map first past $F$ and then past $P$ in the same
way proves the second identity in~\eqref{eq:central}.
We have $U_{PF}\subseteq U_P\cap U_F$, again by moving $P$.
For distinct minimum supports $U_P,U_F$ the intersection has smaller
dimension, forcing $U_{PF}=0$.

Choose one representative per minimum support. These representatives
are linearly independent in $\End(A)$. Indeed, compose a finite
linear relation on the right by one representative $F$ and evaluate
with $R$. Only the term with $F$ survives, and its coefficient
must vanish since $U_F\ne0$. This proves finiteness.

For $fR(a,b)=S(pa,qb)$, conjugation by $p,q$ takes adjoint pairs
to adjoint pairs. The inverse operation gives every pair for $S$,
so the universal condition in~\eqref{eq:central} is preserved.
Conjugating $P$ by $p$ sends its support to $fU_P$. The same argument
with the inverse maps proves the assertion about minimum supports.
\end{proof}

\begin{lemma}\label{lem:extract}
For a nonempty list $X$ of nonzero columns and $R\ne0$, the distinct
minimum supports of $T_X$ are precisely the subspaces $x_i\otimes U$
for $i\in I$ and $U\in\cU(R)$. Two such subspaces coincide precisely
when the directions and the auxiliary subspaces coincide.
\end{lemma}
\begin{proof}
Let $(F,G)$ be an adjoint pair for $T_X$. Putting the first input at
label $j$ and the second at $i$ gives
\begin{equation}\label{eq:off}
 x_i\otimes R(F_{ij}a,b)=x_j\otimes R(a,G_{ji}b).
\end{equation}
For different directions both sides vanish. If $x_i=t x_j$ then
$(t F_{ij},G_{ji})$ is an adjoint pair for $R$.

Now let $P$ be a central projection for $T_X$. The coordinate projections on the
two input legs onto any given label form an adjoint pair. Commuting $P$
with the first projection after evaluation gives
\[
         R((Pa)_i,v)=R(P_{ii}a_i,v)
         \qquad(a\in A^I,\ v\in B).
\]
This holds even for repeated points. Taking $a$ supported at $i$ and applying the identity also to
$Pa$ gives $R((P^2a)_i,v)=R(P_{ii}^2a_i,v)$. Evaluated idempotence
of $P$ therefore gives that of $P_{ii}$. Testing commutation with adjoint pairs supported at $i$
shows that $P_{ii}$ is a central projection for $R$. Consequently
\begin{equation}\label{eq:supportsum}
                 U_P=\sum_{i\in I} x_i\otimes U_{P_{ii}} .
\end{equation}
One inclusion follows by expansion, the other by taking both inputs
at $i$. No direct sum is required.

Conversely choose a central projection $p$ for $R$ and place it on
the diagonal at \emph{all} occurrences of one direction, using zero
elsewhere. The same placement of an adjoint gives its partner, and
evaluated idempotence holds label by label. For commutation test
each pair of blocks in~\eqref{eq:off}. On distinct directions the
evaluations still vanish, since $p$ has an adjoint. At parallel
columns either both diagonal entries are zero or commutation is
exactly the identity for $(tF_{ij},G_{ji})$ above. Thus the placement
is central and has support $x_i\otimes U_p$ for a representative $x_i$
of the chosen direction.

Since $u\mapsto x_i\otimes u$ is injective, this construction and
\eqref{eq:supportsum} give the same least positive support dimension
for $R$ and $T_X$. At that dimension any nonzero summand must be the
whole support. For different directions the ambient spaces
$x_i\otimes C$ intersect in zero, and within one direction injectivity
separates the subspaces.
\end{proof}

For a bilinear map $R$ and a subspace $U$ of its output, define
\[
 A_R(U)=\{a:R(a,B)\subseteq U\},\qquad
 \omega_R(U)=\dim A_R(U)-\dim A_R(0).
\]
Here $A_R(0)$ is the left radical. The weight is positive for any
nonzero support $U_p$ because some $pa$ is outside the radical.
A local equivalence with output map $f$ identifies the two input
subspaces with their counterparts for $fU$ and $0$, so preserves
the weight.

\begin{lemma}\label{lem:mult}
If $m_i$ labels of $X$ represent the direction of $x_i$, then
\[
           \omega_{T_X}(x_i\otimes U)=m_i\,\omega_R(U).
\]
\end{lemma}
\begin{proof}
Test membership in the defining input space by placing the second
input at one label at a time. At labels parallel to $x_i$, the first
input must belong to $A_R(U)$. At every other label it must lie in
$A_R(0)$. These independent conditions suffice by summation.
For the radical all labels require $A_R(0)$. Subtract the dimensions.
\end{proof}

\begin{proof}[Proof of invertible cancellation in Theorem~\ref{thm:main}]
Repeat each $U\in\cU(R)$ exactly $\omega_R(U)$ times, obtaining a
nonempty finite list $\cU$. By Lemmas~\ref{lem:extract} and~\ref{lem:mult},
repeating each minimum support of $T_X$ by its own weight produces
exactly $\cA(X,\cU)$. A local equivalence transports these lists,
including multiplicities, by Lemma~\ref{lem:central} and invariance
of the weights. Apply Theorem~\ref{thm:rec}. If $I$ is empty, take
the empty permutation and the identity.
For the bare implication $L_X\leqv L_Y\Rightarrow X\pe Y$ take
$R(a,b)=ab$ on $K$. The identification $V\otimes K\simeq V$
then carries $T_X$ to $L_X$ and $T_Y$ to $L_Y$.
\end{proof}

\section{One local image in the limit}\label{sec:deg}

We now work over $\C$. We first count the independent eigenvalues
on the columns. This controls the rank of the differential of the
local action. We then show that a degeneration preserving this rank
is already attained by invertible maps.

\subsection{Dimensions at the two endpoints}

For $S\subseteq I$ write $V_S=\spann\{x_i:i\in S\}$. Two labels lie in
the same column component when no partition $S,I\setminus S$ with
$V_S\cap V_{I\setminus S}=0$ separates them. Write $b_X$ for the number
of components.

\begin{lemma}\label{lem:components}
The possible lists of eigenvalues
\[
 E_X=\{d\in\C^I:\exists H\in\End(V),\ Hx_i=d_i x_i\text{ for all }i\}
\]
are exactly the functions constant on each component.
In particular $\dim E_X=b_X$.
\end{lemma}
\begin{proof}
This space contains constants and is closed under pointwise
multiplication by composition of endomorphisms. Group labels that
agree on every element of $E_X$. For one class and each index outside
it, choose a separating function and rescale after subtracting a constant
to give one on the class and zero at that index. The product is the
indicator of the class. An indicator of a set $S$ belongs to $E_X$
exactly when the two spans above are disjoint. Indeed the corresponding
operator fixes one span and kills the other, and conversely one can
project onto the first along a complement containing the second.
Hence the classes are the components, and their indicators give the
claimed space.
\end{proof}

\subsection{Three dimension formulas}\label{sec:dimensions}

Let $n=|I|$, $d=\dim V$ and
\[
 r_X=\dim\spann\{x_i:i\in I\},\qquad
 p_X=\#\{(i,j):K x_i=K x_j\}.
\]
Here and below $K=\C$. A direction of multiplicity $m$ contributes
$m^2$ to $p_X$. Write $a,b,c$ for the dimensions of $A,B,C$,
$s=\dim\spann R(A,B)$, and
$\delta=a\delta_A+b\delta_B$, where $\delta_A,\delta_B$ are the
dimensions of the two input radicals.

\begin{lemma}\label{lem:outputrank}
The span of the values of $T_X$ has dimension $r_X s$.
If $T_X\degto T_Y$ then $r_Y\le r_X$.
\end{lemma}
\begin{proof}
The span is $\spann X\otimes\spann R(A,B)$ inside $V\otimes C$.
One inclusion follows by expansion and the other by placing both
inputs at any chosen label. The two inclusions of factors have linear
left inverses, so the tensor product embeds. The dimension cannot
increase under local maps, or upon taking limits since independence
of a finite list is open. Cancel $s>0$.
\end{proof}

In the space of bilinear maps $A\times B\to C$ put
\[
 \mathcal L=\{R(P\,\cdot,\cdot)\},\qquad
 \mathcal M=\{R(\cdot,Q\,\cdot)\},\qquad
 \mathcal N=\{H R\},
\]
where $P,Q,H$ range over endomorphisms of $A,B,C$.
Write $W_R=(\mathcal L+\mathcal M)\cap\mathcal N$ and set
\[
 h=\dim(\mathcal L\cap\mathcal M),\quad
 w=\dim W_R,\quad
 z=\dim(\mathcal L\cap\mathcal M\cap\mathcal N).
\]
All three are positive since each intersection contains $R\ne0$.

Let $J(T)$ denote the space of adjoint pairs for $T$. Let $J_3(T)$
denote the space of triples satisfying
$T(Pu,v)=T(u,Qv)=S T(u,v)$ for every $u,v$.
Put $D_T$ for the differential of the local action map at the identity,
\begin{equation}\label{eq:tangent}
        D_T(P,Q,S)(u,v)=T(Pu,v)+T(u,Qv)+S T(u,v).
\end{equation}

\begin{proposition}\label{prop:dimensions}
For every list of nonzero columns, with $e_X=dc(dc-r_Xs)$,
\begin{align*}
 \dim J(T_X)&=n^2\delta+h p_X,\\
 \dim J_3(T_X)&=n^2\delta+e_X+z b_X,\\
 \dim\ker D_{T_X}&=n^2\delta+e_X+h p_X+w b_X .
\end{align*}
\end{proposition}
\begin{proof}
Each ordered pair of labels has its own two input blocks
$P_{ij},Q_{ji}$. Their evaluations have kernels of dimensions
$a\delta_A,b\delta_B$ because the block images must lie in the
respective radicals. At different directions both evaluations in
\eqref{eq:off} vanish. At parallel columns, after absorbing a nonzero
scale, their common value ranges over $\mathcal L\cap\mathcal M$.
This gives $\delta$ parameters per ordered pair and $h$ extra for each
parallel pair, including the diagonal. This proves the first formula.

For the differential kernel, record
$F_i(u,v)=R(P_{ii}u,v)+R(u,Q_{ii}v)$. On the diagonal
\begin{equation}\label{eq:diag}
       S(x_i\otimes R(u,v))=-x_i\otimes F_i(u,v).
\end{equation}
Contracting the first factor with a functional taking value one at
$x_i$ gives $F_i\in W_R$. For fixed $u,v$ and $\ell\in C^*$ the map
$t\mapsto-(1\otimes\ell)S(t\otimes R(u,v))$ has eigenvalues
$\ell F_i(u,v)$ on the $x_i$. By Lemma~\ref{lem:components} the $F_i$
are constant within each component.

Conversely assign any $F\in W_R$ independently to each component.
Choose diagonal input blocks realizing the assigned maps and use
zero off the diagonal. For each component $k$, write its map as
$H_kR$ and choose $E_k$ realizing the component indicator as in
Lemma~\ref{lem:components}. Then $S=-\sum_k E_k\otimes H_k$ works.
This gives $w b_X$ parameters. When all recorded values vanish,
$S$ must kill the span in Lemma~\ref{lem:outputrank}, contributing
$e_X$ parameters. The remaining input equation is the adjoint
equation with a sign on $Q$, giving the last formula.

For $J_3$, the common value on the diagonal belongs to the triple
intersection and is again constant on components, now using the
positive sign in the output equation. The same component construction
realizes every assignment. At different labels the output term is
zero even for parallel columns, so each input evaluation vanishes
separately. When the diagonal values also vanish this leaves
$n^2\delta$ input parameters and $e_X$ output parameters.
\end{proof}

\begin{corollary}\label{prop:rank}
For simple spanning $X$ one has
$\dim\ker D_{T_X}=\mu+w b_X$, where $\mu$ depends only on $I,V,R$.
\end{corollary}
\begin{proof}
In Proposition~\ref{prop:dimensions} put $r_X=d$ and $p_X=n$.
Equivalently, in the kernel of the recording map, each off-diagonal
input evaluation vanishes separately, $F_i=0$ on the diagonal, and
$S$ kills $V\otimes\spann R(A,B)$. This space is independent of $X$.
\end{proof}

\begin{corollary}\label{cor:concise}
Suppose $R$ is concise, meaning that both its input radicals vanish
and its values span $C$. Write $\pi:\ker D_R\to\End(C)$ for the
third projection. For simple spanning $X$ we have
\[
 \dim\ker D_{T_X}= |I|\dim\ker\pi + b_X\dim\operatorname{im}\pi .
\]
\end{corollary}
\begin{proof}
On $\ker D_R$ the input contribution is $-S R$ by~\eqref{eq:tangent}.
Its range is $W_R$ and its kernel is $\ker\pi$, since the values of
$R$ span $C$. Thus $\dim W_R=\dim\operatorname{im}\pi$.
In the kernel of the recording map above, the off-diagonal blocks
vanish by the radical conditions, and $S=0$ since it kills a spanning
set. The diagonal pairs, each with zero output operator, form an
arbitrary list of $|I|$ elements of $\ker\pi$. Conversely every such
list gives a kernel element by diagonal placement. This computes $\mu$.
\end{proof}

\subsection{Why equal differential rank prevents a proper degeneration}

The orbit dimension drop for algebraic group actions is classical
\cite[Proposition~1.11]{Brion}. We give a direct argument for the
usual topology, so the rank needed in Proposition~\ref{prop:dimensions}
can be read directly from~\eqref{eq:tangent}.

\begin{lemma}\label{lem:orbit}
Suppose $T\degto T'$ and $\operatorname{rank}D_T=
\operatorname{rank}D_{T'}=r$. Then $T\leqv T'$.
\end{lemma}
\begin{proof}
Write $gZ$ for the local action on a bilinear map $Z$.
The triples of endomorphisms form a finite-dimensional algebra $G$
using opposite multiplication on the two input slots. Its units act
invertibly and are dense. Indeed, subtracting a scalar multiple of
the identity gives a unit outside the finite spectrum. Thus $T'$ lies in the closure of the orbit
$\mathcal O=G^\times T$.
We will move orbit points near $T'$ into a single finite slice.
The unit moving each point may vary, but all these units will lie
in one compact set, allowing us to pass to the limit.

We first show that for every linear projection $\pi$ of the space of
bilinear maps to $\C^r$, the set
\[
                    \{Z\in\mathcal O:\pi Z=w\}
\]
is finite, possibly empty, for a dense set of $w$. Take a complement $E$ of
$K=\ker D_T$ in $G$, so $\dim E=r$. For $k\in K$ we have
$\exp(k)T=T$ because the curve $t\mapsto\exp(tk)T$ has derivative zero
at the origin and hence everywhere by the group law. The derivative of
$(u,k)\mapsto(1+u)\exp(k)$ at zero on $E\times K$ is
$(u,k)\mapsto u+k$, which is surjective. The inverse function theorem
therefore shows that any polynomial identity on $(1+E)T$ holds for
$gT$ in a neighborhood of $1$. It holds for every $g$ by restriction
to the line from $1$ to $g$.

Fix coordinates on the space of bilinear maps. For each coordinate
$c$, the $r$ coordinates of $\pi((1+u)T)$
and $c((1+u)T)$ are $r+1$ polynomials in $r$ variables. Since the polynomial ring has
transcendence degree $r$, they satisfy a nonzero relation $P_c$. By the preceding paragraph,
$P_c(\pi Z,c(Z))=0$ on $\mathcal O$. Multiply these finitely
many $P_c$ to obtain a nonzero polynomial $P$. Choose $w$ such that
$P(w,t)$ is nonzero as a polynomial in $t$. Such $w$ are dense since
otherwise $P$ vanishes on a nonempty open set. Every coordinate of
every point in the fiber is now a root of the same nonzero polynomial,
which proves the claim.

Now choose $\pi$ so that $\pi D_{T'}$ is onto. The map
$(g,Z)\mapsto(\pi(gZ),Z)$ has surjective derivative at $(1,T')$.
It maps a neighborhood there onto a set containing a neighborhood
of $(\pi T',T')$. We may restrict $g$ to a compact neighborhood $L$
of $1$ in $G^\times$. Choose a nearby $w$ as above. Every $Z$ in a
sufficiently small neighborhood of $T'$ can be sent by some $g\in L$
to the slice $\pi=w$. For $Z\in\mathcal O$ this lands in the finite
fiber. The set of points sent by some $g\in L$ into that finite set is
closed, by compactness of $L$. Consequently it contains $T'$.
Since every $g\in L$ is invertible, $T'$ belongs to $\mathcal O$.
\end{proof}

\begin{remark}\label{rem:action}
The proof applies to a finite-dimensional complex normed algebra $G$
acting continuously by linear maps on a finite-dimensional complex
space. Require polynomial dependence on the parameter, meaning that
$t\mapsto(1+L(t))Z$ has polynomial coordinates for every linear
$L$ from a finite-dimensional coordinate space and every $Z$.
Suppose the action respects multiplication and the identity, and the joint
action has strict differential $(h,u)\mapsto D_Z h+u$ at $(1,Z)$.
Under these conditions equal differential ranks again force a limit
of images to be a unit image.
\end{remark}

\subsection{Which changes are forced by a proper limit}

\begin{lemma}\label{lem:three}
Under one-term degeneration the dimensions of $J$, $J_3$ and
$\ker D$ cannot decrease.
\end{lemma}
\begin{proof}
Local equivalences transport all three systems by conjugation on
the endomorphisms, so preserve their dimensions. By density we can
take invertible approximants as in Lemma~\ref{lem:orbit}. Each system
is the kernel of a linear map with coefficients continuous in $T$.
The rank of such a map cannot increase at the limit.
\end{proof}

Write $\rho_X=\operatorname{rank}D_{T_X}$.

\begin{corollary}\label{cor:strata}
If $T_X\degto T_Y$ then $p_X\le p_Y$. If also $r_X=r_Y$, then
$b_X\le b_Y$ and
\[
             \rho_X-\rho_Y=h(p_Y-p_X)+w(b_Y-b_X).
\]
In a degeneration at equal column rank with $X\not\pe Y$,
at least one count strictly increases. In particular, for $r_X=r_Y$, $p_X=p_Y$ and $b_X=b_Y$,
$T_X\degto T_Y$ is equivalent to $X\pe Y$.
\end{corollary}
\begin{proof}
Use Lemma~\ref{lem:three} with the first two formulas in
Proposition~\ref{prop:dimensions} and $h,z>0$. The last formula gives
the rank difference. If both counts agree, Lemma~\ref{lem:orbit}
gives a local equivalence and invertible cancellation gives $X\pe Y$.
The converse follows from the maps in Section~\ref{sec:question}.
\end{proof}

\begin{proof}[Proof of the degeneration case of Theorem~\ref{thm:main}]
Lemma~\ref{lem:outputrank} gives $r_Y\le r_X$, with equality when
$Y$ spans. If $Y$ is simple, $p_Y=n$ is minimal. Thus $p_X=n$ by
Corollary~\ref{cor:strata}, and $X$ must also be simple.
At equal column rank it follows that a proper degeneration
has $b_X<b_Y$ and the rank drop is exactly $w(b_Y-b_X)$.
This proves the claim when $b_Y\le b_X$. If $b_Y\le1$, use $b_X\ge1$
for a nonempty list and $b_X=b_Y=0$ for the empty list.
\end{proof}

\section{Products of configurations on lines}\label{sec:prod}

Let $D$ be a finite set of digit positions. At each $i\in D$ take
a simple list $X_i=(x_{i,u})_{u\in J_i}$ in $\C^2$ with at least three
points. The product configuration consists of
\[
           v_a=\bigotimes_{i\in D} x_{i,a_i},
           \qquad a\in\prod_{i\in D}J_i .
\]
The letters and even their number may vary with the position.

\begin{corollary}\label{cor:prod}
Index the positions of both products by the same finite set $D$.
Suppose each product has $M$ words and identify their word sets by
any bijection $\tau$. For every $R\ne0$, a one-term degeneration of
the grouped records exists exactly when there is a permutation $p$
of $D$ such that the letter configurations at $i$ in the first
product and at $p(i)$ in the second are projectively equivalent
for every $i\in D$.
In that case the records are locally equivalent even without $R$.
\end{corollary}

\begin{proof}
The product spans since the letters in each position span $\C^2$.
A product of linear forms nonzero at the letters of a fixed word
is nonzero on that word. For a different word we may also make
the form in one differing position vanish on its letter, so the
product is simple.

A \emph{fiber} fixes all positions except one. Inserting a vector
at the free position, with all other factors fixed, embeds $\C^2$
linearly into the product space. Indeed, on any nonzero input the
output is a product of nonzero vectors. The fiber therefore lies on
a projective line. For any linear operator $H$ satisfying
$Hv_a=d_a v_a$ for every word $a$, the scalars $d_a$ agree along
each fiber. For a third point in the span
of two distinct ones, evaluate its eigenvector equation with a functional
that kills one endpoint and is nonzero at the third point. Its eigenvalue
must equal that of the other endpoint. Interchange the two endpoints.
Changing one position at a time
connects all words, so Lemma~\ref{lem:components} gives one component.

Call a set of at least three collinear words a \emph{maximal line}
if it is maximal under inclusion among collinear sets of words.
We show that these maximal lines are precisely the fibers. Suppose $v_c$ lies in the span of $v_a,v_b$
for three different words. If $c_i\ne a_i$ and $c_j\ne b_j$ with
$i\ne j$, choose a product of linear forms nonzero on $v_c$ that
kills $v_a$ in position $i$ and $v_b$ in position $j$. This
contradicts the span condition. Thus the two nonempty sets of differing
positions must be the same singleton. All three words belong to the
same fiber, and any other word on their line lies in this fiber too.

By Theorem~\ref{thm:main} a degeneration gives a projective equivalence
of the word configurations. Fix one word. The maximal lines through it
correspond bijectively to the digits. The equivalence sends these
lines to distinct lines through its image. In particular it induces
a permutation of the digits. To recover the letters of one digit,
compose the source embedding of $\C^2$ with the equivalence and
a left inverse of the target embedding. The resulting linear map
takes the source letters to nonzero multiples of all target letters
in the matched digit. These span $\C^2$, so the map is invertible. In the reverse
direction, permute tensor positions and tensor the letter isomorphisms.
Each word is rescaled by the product of its letter scales, giving the
projective equivalence of the products. Apply Theorem~\ref{thm:main}.
\end{proof}

\begin{remark}\label{rem:multiplicity}
One can also count over all base words. If a fixed projective type of
$k\ge3$ points occurs on $s$ maximal lines, its digit multiplicity is $sk/M$.
Indeed a digit of that type paired with a base word specifies one of
these lines, and the same line arises from exactly its $k$ words and
that one digit. This count does not require equal alphabet sizes.
\end{remark}

\section{From tensors to a common limit of columns}\label{sec:det}

We first address the size of a diagonal catalyst. A change on the
label legs need not preserve any individual label. Nevertheless,
taking determinants of all the slices recovers a \emph{single}
matching of the columns in a limit. Throughout this section the field
is $\C$. We allow repetitions and even allow zero source columns.

\begin{lemma}[Determinant test]\label{lem:determinant}
If every $y_i$ is nonzero, then $L_X\degto L_Y$ if and only if there
exist a permutation $\sigma$ of $I$, maps $F_n\in\End(V)$ and scalars
$c_{ni}$ such that
\begin{equation}\label{eq:scaled}
              c_{ni}F_n x_i\longrightarrow y_{\sigma(i)}
                \qquad(i\in I).
\end{equation}
In particular, for this same $\sigma$ and every $S\subseteq I$,
\[
 \dim\spann\{y_{\sigma(i)}:i\in S\}
       \le \dim\spann\{x_i:i\in S\}.
\]
\end{lemma}
\begin{proof}
The reverse implication uses the permutation on both label legs,
the scales on one of them and $F_n$ on the output. The rank bound
follows from~\eqref{eq:scaled} since independence is open.

Conversely take a sequence with input maps $P_n,Q_n$ and output
$F_n$. Applying $\ell\in V^*$ gives a matrix
$P_n^{\mathsf T}\operatorname{diag}(\ell F_n x_i)Q_n$. Thus
\begin{equation}\label{eq:detlimit}
  a_n\prod_i\ell F_nx_i\longrightarrow\prod_i\ell y_i,
        \qquad a_n=\det P_n\det Q_n.
\end{equation}
Some $\ell$ avoids all $y_i$, since finitely many proper hyperplanes
cannot cover $V^*$. Hence all $F_nx_i$ are eventually nonzero.
Normalize them to unit length and take one subsequence on which all
normalized vectors converge, say to $u_i$. For any $\ell,d\in V^*$,
\[
   \prod_i\ell u_i\prod_i d y_i=\prod_i\ell y_i\prod_i d u_i .
\]
Indeed, before passage to the limit, multiply the expression on the
left of~\eqref{eq:detlimit} for $d$ by the product of the normalized
$\ell$-values. Interchanging $\ell,d$ gives exactly the same number.

Choose $d$ nonzero on all $u_i,y_i$. Divide each vector by its own
$d$-value, writing the normalized vectors as $\widehat u_i,\widehat y_i$.
Choose $k\in V^*$ separating all distinct vectors in the combined
lists, again by avoiding finitely many hyperplanes. In particular,
$k\widehat u_i=k\widehat y_j$ implies $\widehat u_i=\widehat y_j$.
Taking $\ell=t d-k$ gives
\[
 \prod_i(t-k\widehat u_i)=\prod_i(t-k\widehat y_i).
\]
Equality of root multiplicities gives a permutation with
$\widehat u_i=\widehat y_{\sigma(i)}$. Rescaling the convergent unit
vectors by $d y_{\sigma(i)}/d u_i$ and renumbering the subsequence
gives~\eqref{eq:scaled}.
\end{proof}

Write $X^{\oplus q}$ for the $q$ copies of $X$ in separate summands of
$V^{\oplus q}$. Its column $(h,i)$ is $x_i$ in summand $h$ and zero
elsewhere. Distinguish this from repeating each column $r$ times in
the \emph{same} space $V$, which we denote by $X^{[r]}$.

\begin{lemma}\label{lem:copies}
For $q\ge1$ one has
\[
 T_X(G_q)\degto T_Y(G_q)
       \quad\Longleftrightarrow\quad L_{X^{\oplus q}}\degto L_{Y^{\oplus q}}.
\]
For $q=1$ this is precisely the bare degeneration $L_X\degto L_Y$.
For $r\ge1$ and $y_i\ne0$ for all $i$,
$L_{X^{[r]}}\degto L_{Y^{[r]}}$ is equivalent to $L_X\degto L_Y$.
\end{lemma}
\begin{proof}
In~\eqref{eq:mixed} with $G_q$, reorder both inputs by $(h,i)$ and
identify $V\otimes\C^q$ with $V^{\oplus q}$. This gives the indicated
record by a fixed change of coordinates at both endpoints.
For repetitions, the same column limit works in every copy. Conversely,
in~\eqref{eq:detlimit} both products acquire an exponent $r$, with a
single determinant factor $a_n$ for the full input maps. The same proof
gives equality of the $r$th powers of the two monic polynomials. Divide
each root multiplicity by $r$ to obtain the original matching.
\end{proof}

\begin{corollary}\label{cor:dot}
For $q,r\ge1$ define a bilinear map $G_{q,r}$ by
\[
      G_{q,r}(a,b)_h=\sum_{j=1}^r a_{hj}b_{hj}\qquad(1\le h\le q).
\]
If all target columns are nonzero then
$T_X(G_{q,r})\degto T_Y(G_{q,r})$ if and only if
$T_X(G_q)\degto T_Y(G_q)$.
\end{corollary}
\begin{proof}
This time the output has $q$ summands and each column in a summand
occurs $r$ times. Apply both parts of Lemma~\ref{lem:copies}.
\end{proof}

\section{Exactly which diagonal catalysts work}\label{sec:divisor}

The determinant test makes all dependent sets visible under one
permutation. We design configurations whose dependent sets force
an integer allocation. We then realize every feasible allocation by
a single sequence of output maps.

\subsection{Splitting a block into two circuits}

Partition $I$ into $a$ blocks and subdivide each block into three
nonempty parts. Prescribe the relations of $X$ by requiring
\[
   \sum_i z_i x_i=0
   \quad\Longleftrightarrow\quad
   \begin{gathered}
     \text{on each block $z$ is constant on the three parts,}\\
     \text{with respective values $\alpha,\beta,\gamma$ satisfying }
                  \alpha+\beta+\gamma=0 .
   \end{gathered}
\]
The three values may vary between blocks. Independently partition $I$
into $2a$ nonempty sets called circuits. Prescribe
$\sum_i z_i y_i=0$ exactly when $z$ is constant on each circuit.

\begin{lemma}\label{lem:present}
Suppose every two parts of a block have combined size at least three
and every circuit has size at least three. Then both lists exist,
are simple and span a common space of dimension $|I|-2a$.
They have $a$ and $2a$ column components, respectively.
\end{lemma}
\begin{proof}
Use the images of the coordinate vectors in the quotient of $\C^I$
by each prescribed relation space. The dimensions removed are two
per block and one per circuit. Choose isomorphisms of the two
quotients with the same $V$. Under the size conditions every nonzero
relation has at least three nonzero entries, proving simplicity.
In $Y$ a set is dependent exactly when it contains a whole circuit.
Indeed, a nonzero relation is constant and nonzero on at least one
circuit, and the indicator of any circuit is a relation. Thus our
designated circuits are precisely the minimal dependent sets.

A diagonal multiplier on $\C^I$ induces an operator on the quotient
exactly when it preserves the relations. On a circuit, testing the
constant relation forces the multiplier to be constant. On a block,
test $(1,0,-1)$ and $(0,1,-1)$ on the three parts. In the first test the
multiplier must be constant with the same value on the first and third
parts. In the second the same holds on the second and third parts.
Conversely all blockwise or circuitwise constants work. Thus the
dimensions of the eigenvalue spaces are $a$ and $2a$, respectively,
which gives the component counts by Lemma~\ref{lem:components}.
\end{proof}

A \emph{split} chooses one part of a block and joins the other two,
giving two lengths. For $q$ copies, make a choice separately in
every copy of every block. The choices \emph{match} if the resulting
multiset of lengths is $q$ copies of the multiset of circuit sizes.

\begin{proposition}\label{prop:split}
For the simple spanning lists just constructed and every $q\ge1$,
\[
        T_X(G_q)\degto T_Y(G_q)
        \quad\Longleftrightarrow\quad
        \text{there are matching splits for $q$ copies.}
\]
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:copies} we may work on the repeated direct sums.
A relation in a direct sum is precisely a relation in each summand,
so the two descriptions still apply with $qa$ blocks and $2qa$
circuits. Allow the permutation in Lemma~\ref{lem:determinant} to
mix summands, and use it to view the target circuits on the source
labels.

In each block the complement of any one part \emph{within the block}
is dependent. Its image is dependent, hence contains an entire target
circuit. The three complements have empty common intersection. Thus at
least two different circuits lie in each block. Since the blocks are
disjoint and the circuits nonempty, this accounts for all $2qa$
circuits. Exactly two lie in each block and they cover it.
Each part is disjoint from at least one of the two circuits, so lies
entirely in the other. Partitioning three nonempty parts into two
nonempty groups gives precisely a split. Figure~\ref{fig:split}
shows the three complements once the split is known.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,x=1.65cm,y=.68cm]
\node at (-1.1,3) {Part omitted};
\node at (1.5,3) {Dependent complement};
\node at (4.5,3) {Circuit contained};
\foreach \i/\a in {2/P,1/Q,0/H}{
  \node at (-1.1,\i) {$\a$};
  \foreach \j/\b in {0/P,1/Q,2/H}{
    \ifnum\numexpr\i+\j\relax=2
      \node at (\j+.5,\i) {--};
    \else
      \fill[black!12] (\j,\i-.38) rectangle (\j+1,\i+.38);
      \node at (\j+.5,\i) {$\b$};
    \fi
  }
}
\draw[thick] (1,1.62) rectangle (3,2.38);
\draw[thick] (0,.62) rectangle (1,1.38);
\draw[thick] (0,-.38) rectangle (1,.38);
\node at (4.5,2) {$Q\cup H$};
\node at (4.5,1) {$P$};
\node at (4.5,0) {$P$};
\end{tikzpicture}
\caption{One source block with parts $P,Q,H$. In each row the
shaded parts form the complement of the omitted part. The box
marks a full target circuit for the split $P,\ Q\cup H$.}
\label{fig:split}
\end{figure}

Conversely, match lengths and choose bijections of labels within each
matched pair of sets. Reindex the target accordingly. In a block call
the chosen part $P$ and the other parts $Q,H$. The two target
circuits are $P$ and $Q\cup H$. Fix $p\in P$. Define two linear maps
on coefficient vectors, simultaneously on all blocks, by
\[
\begin{array}{c|ccc}
             &i\in P&i\in Q&i\in H\\ \hline
       (A z)_i&z_i&0&0\\
       (B z)_i&0&z_i+z_p&-z_i .
\end{array}
\]
Both send source relations to target relations, since
$\beta+\alpha=-\gamma$. Thus each induces a map from the source
quotient to the target quotient, denoted by $\bar A,\bar B$.
Use $F_n=(n+1)\bar A+\bar B$. On $P$ divide by $n+1$, on $Q$ keep
the scale one, and on $H$ use $-1$. The extra term
$\sum_{i\in Q} y_i$ in the image at $p$ disappears after division
by $n+1$. Every scaled column tends to its assigned target, proving
the assertion by Lemma~\ref{lem:determinant}.
\end{proof}

\subsection{A prescribed divisor}

Fix $m\ge2$ and set $k_j=m+1+j$ for $0\le j\le 2m$. For
$j=1,\dots,2m-1$ take one source block with the following part sizes,
and two target circuits of the indicated lengths.
\[
\begin{array}{c|c|c}
 &\text{source parts}&\text{target lengths}\\ \hline
 j\ne m &(k_{j-1},k_j,1)&(k_{j-1},k_{j+1})\\
 j=m &(k_0,k_m,m)&(k_{m-1},k_{m+1})
\end{array}
\]
Both totals in each row are $2k_j$. The size hypotheses of
Lemma~\ref{lem:present} hold. The last part has size less than $k_0$,
so it cannot stand alone. Choosing the second part gives the
\emph{equal} split $(k_j,k_j)$. Choosing the first gives the
\emph{unequal} split $(k_{j-1},k_{j+1})$, except at the central row
$m$, where it gives $(k_0,k_{2m})$.

\begin{samepage}
\begin{example}\label{ex:thirty}
For $m=2$ we have $30$ labels and target lengths $3,4,5,5,6,7$.
The table gives the only possible splits in a match.
\begin{center}
\begin{tabular}{ccc}
\toprule
Source parts & Equal split & Unequal split\\
\midrule
$(3,4,1)$ & $4+4$ & $3+5$\\
$(3,5,2)$ & $5+5$ & $3+7$\\
$(5,6,1)$ & $6+6$ & $5+7$\\
\bottomrule
\end{tabular}
\end{center}
One copy cannot supply exactly one $4$. The obstruction persists for
every odd number of copies, since fours occur in pairs. With two
copies we use each entry of the last two columns once. Reading off the
lengths gives $3,4,5,5,6,7$ twice.
\end{example}
\end{samepage}

\begin{lemma}\label{lem:weight}
Matching splits for $q$ copies require $m\mid q$.
\end{lemma}
\begin{proof}
Give length $k_j$ weight $h_j=\min(j,2m-j)$. Compared with taking
all equal splits, the target loses two units per copy, all at row $m$.
An unequal split away from $m$ makes no change in weight, and a
central unequal split loses $2m$ units. If there are $u$ such splits,
then $2q=2mu$.
\end{proof}

\begin{lemma}\label{lem:counting}
Every positive multiple $q$ of $m$ admits matching splits.
\end{lemma}
\begin{proof}
Let $q=mr$. At each $j\ne m$ use $r(m-h_j)$ unequal splits, and at
$j=m$ use $r$ unequal splits. Fill the remaining copies with equal
splits. To check each length, assign arbitrary integer values $f_j$
to the lengths $k_j$. Write $D_j=f_{j-1}+f_{j+1}-2f_j$ and
$H=f_0+f_{2m}-2f_m$. Collecting coefficients gives
\[
        \sum_{j=1}^{2m-1} h_jD_j=H,
\]
since the second differences of $h$ vanish in the interior except
for $-2$ at $m$, and the two boundary coefficients are one.
The target total minus the supplied total is
\[
 mr\sum_jD_j-r\sum_{j\ne m}(m-h_j)D_j-rH
       =r\Big(\sum_jh_jD_j-H\Big)=0.
\]
Taking the indicator of each length proves equality of multiplicities,
so equal lengths can be paired.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:divisor}]
The two lists use $\sum_{j=1}^{2m-1}2k_j=8m^2-2$ labels.
By Lemma~\ref{lem:present} their common dimension is
$8m^2-2-2(2m-1)=8m^2-4m$, and their component counts are
$2m-1$ and $4m-2$. These lists depend only on $m$.
Proposition~\ref{prop:split} and Lemmas~\ref{lem:weight}
and~\ref{lem:counting} give the divisibility criterion.
Use Lemma~\ref{lem:copies} at $q=1$ and Corollary~\ref{cor:dot}
for arbitrary positive widths.
\end{proof}

\section{When the catalyst has no nontrivial central projection}\label{sec:central}

The diagonal catalyst permits its summands to be reassigned. We now
prove that for another class of catalysts even the \emph{existence}
of a degeneration is unchanged. The component counts may differ.

\begin{theorem}\label{thm:central}
Suppose $X,Y$ are simple complex configurations, $Y$ spans $V$, and
$R\ne0$ is concise. If every central projection for $R$ is zero or
the identity, then
\[
              T_X(R)\degto T_Y(R)\quad\Longleftrightarrow\quad L_X\degto L_Y .
\]
\end{theorem}

Since the left radical vanishes, the condition on $R$ says exactly
that the algebra of left endomorphisms admitting an adjoint has no
central idempotent other than zero and one. Indeed, both equalities
in~\eqref{eq:central} can be read before evaluation in this case.

For the forward implication we first recover a matching of labels.
We then remove a changing linear map on $C$ at each matched label.
For the reverse implication apply Lemma~\ref{lem:determinant}.
Lift the permutation to both grouped inputs, rescale one at each
label, and take $F_n\otimes1_C$ on the output. Each term in the finite
sum~\eqref{eq:mixed} then converges as required.

\subsection{Lifting the label projections}

Recall the space $J(T)$ of adjoint pairs. Write $Z(T)$ for the pairs in it commuting componentwise with every pair in $J(T)$.
The space $Z(T)$ is a unital algebra for componentwise multiplication.
Indeed, the adjoint of a product uses the reverse order, and for these
pairs the second components commute. Both spaces are transported by
conjugation under local equivalence.

\begin{lemma}\label{lem:lift}
Let $T_n\leqv T_X$ and $T_n\to T_Y$ under the hypotheses of
Theorem~\ref{thm:central}. Each target label projection on the two
inputs is a limit of idempotents of $Z(T_n)$. For all sufficiently
large $n$ the lifted projections have nonzero first components and
are pairwise orthogonal.
\end{lemma}
\begin{proof}
By~\eqref{eq:off}, simplicity and the vanishing radicals give
block diagonal adjoint pairs, with any adjoint pair of $R$ at each
label. Thus $J(T_X)=J(T_Y)$ and the same holds for $Z$. For both
spaces the dimensions along the sequence agree with those at the
limit.

We use the following observation for subspaces $U_n,U$ of the same
dimension in a fixed finite-dimensional normed space. Suppose every
limit of a subsequence $u_{n_j}\in U_{n_j}$ belongs to $U$. Fix a
projection $P$ onto $U$. Then $\|(1-P)|_{U_n}\|\to0$ by compactness of
the unit sphere. Hence eventually $P|_{U_n}$ is invertible onto $U$
with inverse of norm at most two. Lifting any $u\in U$ by these
inverses gives $u_n\to u$.

Apply this first to $J$, where the adjoint equations pass to the
limit. Then apply it to $Z$. For the latter, test commutation with
an arbitrary limiting adjoint pair by lifting that pair using the
first application. This gives $x_n\in Z(T_n)$ converging to any
target label projection $p$.

To make the lifts idempotent put $e(x)=x^2-x$ and
$s(x)=x-(2x-1)e(x)$. Then
\[
             e(s(x))=(4e(x)-3)e(x)^2.
\]
For some $K>0$ near $p$ we have $\|s(x)-x\|\le K\|e(x)\|/2$ and
$\|e(s(x))\|\le\|e(x)\|/2$. For large $n$ minimize $\|e(x)\|$ on
the nonempty compact set
\[
 \{x\in Z(T_n):\|x-x_n\|+K\|e(x)\|\le K\|e(x_n)\|\}.
\]
This set lies in the chosen neighborhood for large $n$.
It is stable under $s$, since the increase in distance to $x_n$
is at most $K\|e(x)\|/2$ and the second term decreases by at least
that amount.
The minimum is therefore zero. Any minimizer gives an idempotent
converging to $p$.

First components are eventually nonzero since the target label
projections have this property. Products for distinct labels are
idempotent by commutativity and tend to zero. A nonzero idempotent
has norm at least one in a submultiplicative norm, so these products
eventually vanish. There are only finitely many pairs to consider.
\end{proof}

\begin{lemma}\label{lem:frames}
A degeneration $T_X\degto T_Y$ as in Theorem~\ref{thm:central}
gives a permutation $\sigma$, endomorphisms $f_n$ of $V\otimes C$
and $g_{ni}$ of $C$ such that
\begin{equation}\label{eq:frames}
       f_n(x_i\otimes g_{ni}c)\longrightarrow y_{\sigma(i)}\otimes c
                          \qquad(i\in I,\ c\in C).
\end{equation}
\end{lemma}
\begin{proof}
By density take $T_n(a,b)=f_nT_X(p_na,q_nb)\to T_Y$ with invertible
local maps. Conjugate the lifted idempotents of Lemma~\ref{lem:lift}
back to $Z(T_X)$. Their first components are block diagonal and each
diagonal block is a central projection for $R$, hence zero or the
identity. Thus the $|I|$ nonzero first components select disjoint
nonempty subsets of $I$. They must select singletons. Pass to a
subsequence so that the matching of source label $i$ with target
label $\sigma(i)$ is constant.

Write $E_i$ for the first-input projection onto label $i$.
Then $p_n^{-1}E_i p_n\to E_{\sigma(i)}$. Evaluating $T_n$ on inputs
supported at $\sigma(i)$ and applying that moving projection to the
first input yields
\[
 f_n\bigl(x_i\otimes R((p_n)_{i,\sigma(i)}a,(q_n)_{i,\sigma(i)}b)\bigr)
          \longrightarrow y_{\sigma(i)}\otimes R(a,b).
\]
Choose a basis of $C$ from values $R(a,b)$, possible by conciseness.
On each such basis vector define $g_{ni}$ by the displayed inner value
of $R$ on the left. Linear extension proves~\eqref{eq:frames}.
\end{proof}

\subsection{Removing the maps on the auxiliary space}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:central}]
Reindex the target by $\sigma$. Choose a set of labels $B$ for which
the $y_b$ form a basis. Let $\pi_b$ extract the corresponding
$C$-coordinate on $V\otimes C$. Define
\[
 M_n z=\sum_{b\in B} x_b\otimes g_{nb}\pi_b z.
\]
By~\eqref{eq:frames}, $f_nM_n\to1$, so both maps are eventually
invertible. In particular, since $C\ne0$, the $x_b$ span and form a
basis, and all $g_{nb}$ with $b\in B$ are invertible. Put
$F_n=(f_nM_n)^{-1}f_n=M_n^{-1}$. This preserves~\eqref{eq:frames}
because the correction tends to the identity.

Write $x_i=\sum_b\alpha_{bi}x_b$, $y_i=\sum_b\beta_{bi}y_b$ and
$H_{nbi}c=\pi_b F_n(x_i\otimes g_{ni}c)$. Applying $M_nF_n=1$ and
reading the $x_b$-coordinate gives
\[
    g_{nb}H_{nbi}=\alpha_{bi}g_{ni},\qquad H_{nbi}\to\beta_{bi}1_C .
\]
Choose a common subsequence on which $w_{nb}g_{nb}$, with
$w_{nb}=1/\|g_{nb}\|$, converges to a nonzero map for each $b\in B$.
Take one functional $\ell$ on $\End(C)$ nonvanishing on these limits.
Set $d_{ni}=\ell(g_{ni})$. For large $n$,
\[
 \frac{\alpha_{bi}d_{ni}}{d_{nb}}
 =\frac{\ell(w_{nb}g_{nb}H_{nbi})}{\ell(w_{nb}g_{nb})}
       \longrightarrow\beta_{bi}.
\]
The linear map sending $x_b$ to $y_b/d_{nb}$ thus sends $d_{ni}x_i$
to a vector tending to $y_i$. Lemma~\ref{lem:determinant} finishes
the proof.
\end{proof}

\paragraph{Scope and formalization.}
The arguments concern single local images. We make no assertion
about limits of sums of such images. The accompanying version of the
\href{https://github.com/ixixi/atg-papers}{Lean library} includes
the proofs in \texttt{ATG/Cancellation}. Its \texttt{FORMALIZATION.md}
maps manuscript labels to declarations. The earlier snapshot
in~\cite{earlier} covers only the results of that version.

\paragraph{Use of AI.}
AI systems contributed candidate arguments, formalization, checks
and drafting. A ChatGPT review of the earlier version proposed the
divisibility construction and extensions of the cancellation results.
Codex agents developed the proofs, wrote and checked the Lean code
and prepared this revision.

\end{document}